\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=26mm,left=27mm,right=27mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,enumitem,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{163554}
\definecolor{sea}{HTML}{006B6D}
\definecolor{rust}{HTML}{A33E1B}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The Fifth Variable: Global Interpretations in Triangle-Free Graphs},pdfauthor={David Ganz},pdfdisplaydoctitle=true,pdfsubject={Finite-variable logic, set theory and Cayley graphs}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\FO}{\mathrm{FO}}
\newcommand{\HF}{\mathrm{HF}}

\newcommand{\N}{\mathbb N}
\newcommand{\cG}{\mathcal G}
\newcommand{\thm}[1]{Theorem~\ref{th:#1}}
\newcommand{\sect}[1]{Section~\ref{sec:#1}}

\newcommand{\Ax}{\mathsf{Ax}}
\newcommand{\Di}{\mathsf{Di}}
\setlist{itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[2]
\title{\vspace{-1.6em}\color{ink}\LARGE The Fifth Variable\\[4pt]\Large Global Interpretations in Triangle-Free Graphs}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle\vspace{-1.3em}
\begin{abstract}
We construct a parameter-free definable class graph in ZF in which sets are represented by edges. Two representing edges lie in the same automorphism orbit precisely when they represent the same set. Five variable names suffice to test equality and membership anywhere in the graph, including the four names for the endpoints. The graph is a triangle-free Cayley graph of diameter two and chromatic number four. It realizes every triangle-free one-point extension over at most three vertices.

The same formulas work for the hereditarily finite sets and, in ZFC, for every $H_{\kappa^+}$ with $\kappa$ infinite, on graphs of the least possible cardinality. We prove a converse for all vertex-transitive graphs with the stated extension property. Four names cannot define the equality of any nontrivial rigid quotient of unordered edges.

For finite elementary abelian Cayley graphs with these geometric properties, satisfiability is decidable with four variables and computably enumerable complete with five. For individual countable graphs in the construction, the five-variable theories realize all Turing degrees. A second construction gives applications to elementary embeddings and monotone arithmetic circuits.
\end{abstract}

\section{Introduction}\label{sec:intro}
Consider two edges $ab$ and $cd$ inducing just two disjoint edges. Suppose one carries a set $x$ and the other carries a set $y$. Can a graph formula decide $x\in y$? In the graphs below, these four endpoints can have exactly the same induced diagram for \emph{every} choice of $x,y$. Moreover every formula with four variable names on these endpoints is determined by that diagram. A fifth name suffices to decide membership.

We write $\FO^k$ for first-order logic with equality and at most $k$ distinct variable names, allowing rebinding. There are no counting quantifiers. The graph language has just one binary adjacency relation. Graphs are undirected, simple and nonempty. A graph is \emph{3-ECTF} if it is triangle-free and for any disjoint finite vertex sets $A,B$ with $|A|+|B|\le3$ and $A$ independent there is a vertex outside $A\cup B$ joined to all of $A$ and none of $B$. We use $\cG$ for the nonempty 3-ECTF graphs of diameter two and chromatic number four that are Cayley graphs of elementary abelian $2$-groups. Only adjacency is retained.

Two notions of interpretation will be useful. In the first, a vertex is held fixed and a copy of the input is read around it. The formulas work at \emph{every} vertex. For sentences we may bind that vertex at the outset. For a question about two given edges the local construction alone is insufficient. Each edge can be read from one of its own endpoints, but those two readings occur in different copies. A \emph{global} interpretation supplies formulas comparing the readings without the choice of a common origin.

The distinction is essential to the variable count. In a direct comparison two edges already occupy four names. Choosing a common origin would consume a fifth, leaving no spare name for a quantified step involving all five values. We instead move one of the edges, with the comparison implemented entirely inside the original graph.

\newpage
\subsection{Main results}
A domain of unordered edges is given by a symmetric predicate on ordered endpoints that implies adjacency. Relations on such edges are invariant under switching either pair of endpoints. A rigid structure has only the identity automorphism.

\begin{theorem}[Global edge interpretation]\label{th:main}
There are fixed parameter-free $\FO^5$ formulas for a domain of edges, equality of represented objects and membership, with the following realizations in $\cG$.
\begin{enumerate}[label=\upshape(\roman*)]
\item In ZF a definable class graph represents the universe $(V,\in)$.
\item In ZFC, for every infinite cardinal $\kappa$, a graph of cardinality $2^\kappa$ represents $(H_{\kappa^+},\in)$.
\item A computably presentable countably infinite graph represents $(\HF,\in)$, the hereditarily finite sets.
\end{enumerate}
Each object has a representative incident with each vertex. Equality classes are exactly the automorphism orbits of the representing edges. Every formula of set theory with at most two free variables translates effectively to $\FO^5$ on arbitrary representatives, uniformly in the three cases. The set-sized graphs have the smallest possible cardinality even among interpretations using arbitrary fixed finite tuple lengths.
\end{theorem}

In (i) the graph is a proper class. We require a definable surjection from the edge domain onto the sets, with the stated kernel and pullback of membership. We never form a set of all orbits. In ZF invariance under definable class automorphisms is a scheme, allowing set parameters, and the automorphisms witnessing equality are explicitly definable with such parameters. In G\"odel--Bernays class theory one can quantify over class automorphisms. All truth translations concerning $V$ are formula by formula.

\begin{theorem}[Obstructions at width four]\label{th:obstruction}
In a 3-ECTF graph every parameter-free $\FO^4$ binary relation on unordered edges is symmetric. In a vertex-transitive 3-ECTF graph, a parameter-free $\FO^4$-definable equivalence relation on a nonempty parameter-free $\FO^4$ domain of unordered edges has only one class if each class is fixed setwise by all automorphisms.
\end{theorem}

In particular a nontrivial rigid structure cannot have such a domain and equality, even allowing arbitrary parameter-free definitions for its other relations. For the specific codes in \thm{main}, equality and membership separately need five names even if correctness is required only on the intended domain.

\begin{theorem}[Finite and countable graphs]\label{th:summary}
Every nonempty finite graph of order $n$ has a parameter-free interpretation on pairs in a graph in $\cG$ of order $O(n^8)$. Its domain, equality and adjacency use five names. Satisfiability over the finite members of $\cG$ is decidable in $\FO^4$ and computably enumerable complete in $\FO^5$. For each Turing degree there is a countably infinite member of $\cG$ whose $\FO^5$ theory and full first-order theory both have that degree.
\end{theorem}

\subsection{What the fifth name does}
First it counts three common neighbors of two vertices, recovering a matrix hidden behind two unnamed sides and two interchangeable bits. Then it transports a pair of indices while retaining a second pair for comparison. The key to the second operation is to forget the old first index \emph{before} quantifying the new second index.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Setting & Information recovered & Proof\\
\midrule
3-ECTF graphs & Four-name elimination and the transitive obstruction & \sect{four}\\
Matching graphs & Sides, bit agreement and matrix incidence & \sect{matrix}\\
Cayley graphs & Local copies and comparison across origins & \sect{cayley}\\
Point and tree codes & Global interpretation of membership & \sect{sets}\\
Finite and countable graphs & Symmetry, satisfiability and theory degrees & Sections~\ref{sec:sym}--\ref{sec:spectra}\\
Linear matching graphs & Elementary maps, weighted tests and choices & Sections~\ref{sec:linear}--\ref{sec:choices}\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Relation to earlier work}
Cherlin records Michael Albert's construction of a sequence of 3-ECTF graphs \cite[Section~13.1]{cherlin}. Even-Zohar and Linial develop the shattered-matrix construction and give Cayley examples \cite[Sections~3--4]{ezl}. See also Letzter and Sahasrabudhe \cite{ls} and Carter's recent work on finite $k$-ECTF graphs \cite{carter}. Here we impose conditions on the supports of rows and columns to \emph{recover} their incidence from the pure graph. The construction uses the failure of the next extension property at a particular nonedge.

The label sums are related to induced embeddings in Cayley graphs due to Babai and S\'os \cite{bs} and Godsil and Imrich \cite{gi}. In the free binary case the set of steps is the connection set of the free Cayley graph of a cone in a suitable basis. Godsil and Rooney \cite[Sections~4--9]{gr} study free Cayley graphs and code quotients. Here the graph to be recovered may have triangles, so an induced embedding in our final graph would in general be impossible. Instead we read it in a definable neighborhood of a second, interpreted relation.

The use of pairing to reduce the number of variables has a long history in relation algebra \cite{tg,fop}. The collapse of well-founded extensional pointed graphs is classical. Shulman \cite[Section~8]{shulman} develops the corresponding representation of material sets. For the connection between finite set theory and arithmetic see Kaye and Wong \cite{kw}. In a different direction, undirecting membership in countable models of ZFC leads to the random graph \cite{ac}. We use all set-sized unary and binary data on an unstructured point domain in the class construction. Capturing the isomorphisms of the codes by graph automorphisms requires space to extend bijections of their domains.

The proofs through \sect{sets} are independent of the later applications. The free construction retains all input symmetries. The small finite construction keeps the number of vertices polynomial. The second half of the paper also uses a linear-size matching graph, for which we make no transitivity claim. It preserves elementary maps and separates the choices of individual input edges.

\section{The two obstructions at width four}\label{sec:four}

\begin{lemma}[Elimination]\label{lem:four}
Across all 3-ECTF graphs, the truth of an $\FO^4$ formula on a tuple is an effectively computable function of the equality and adjacency diagram of its free variables.
\end{lemma}
\begin{proof}
Induct on formulas. At an existential quantifier at most three other names are free in the body. The quantified value is either an old vertex, or a fresh vertex adjacent to some independent subset of the old vertices and no others among them. Precisely these choices are available by triangle-freeness and extension. Take the disjunction of the answers from the induction over the finitely many resulting diagrams.
\end{proof}

\begin{proof}[Proof of \thm{obstruction}]
The diagram of any pair of unordered edges admits a permutation exchanging those edges. For disjoint edges the cross edges form a matching, of size zero, one or two. Each of the three possibilities has this symmetry, as do incident and coincident pairs. Apply Lemma~\ref{lem:four}, using independence of the endpoint orders. This proves symmetry even on an externally specified edge domain, provided both pairs in question are allowed.

For the second assertion the domain must be all edges, since they have the same diagram. Suppose the equivalence has more than one class. Distinct incident edges cannot be equivalent. Otherwise every such pair would be equivalent by elimination, and the graph is connected by extension. Thus each class is a matching. Invariance of each class and vertex-transitivity make every such matching perfect.

Fix a class. Two of its edges $ab,cd$ cannot have just one cross edge, say $ac$. Take $d'$ adjacent to $c$ and avoiding $b,d$ by extension. It is distinct from $a$ since $a$ meets $b$, and it avoids $a$ by triangle-freeness. Now $cd'$ has the same diagram against $ab$ as $cd$ does. This would put two incident edges in the class.

Take any edge outside the chosen perfect matching. Its ends lie on distinct matched edges. The cross edge just chosen must have a second cross edge by the preceding argument. This gives a square with opposite edges equivalent. Elimination implies that \emph{all} opposite edges in squares are equivalent. Consequently two nonadjacent vertices have exactly two common neighbors. Extension gives one and then a second by excluding the first. If $a,b$ had three common neighbors $x,y,z$, the two squares would force $by\sim ax\sim bz$ in the edge equivalence, contradicting the matching property.

We include the short classification needed at this point, related to the Clebsch graph in \cite[Section~12.2]{cherlin}. Fix a square $v_0v_1v_2v_3$ in cyclic order. Every external vertex meets exactly one of its vertices. It cannot meet adjacent ones or give a third common neighbor to opposite ones. If it missed all four, it and $v_0,v_2$ would have a common neighbor by extension, impossible since the only candidates are $v_1,v_3$. Write $S_i$ for the independent set of external vertices meeting $v_i$. There is an external vertex by extension avoiding $v_0,v_1,v_2$. After cyclic renumbering take $x\in S_0$. Counting the two common neighbors of $x$ with each of $v_1,v_3,v_2$ gives respectively one neighbor of $x$ in $S_1$, one in $S_3$ and two in $S_2$. Thus the degree is five by transitivity.

Fix a vertex $o$. The vertices outside its closed neighborhood correspond bijectively to the two-subsets of its five neighbors, by applying the common-neighbor count first to $o$ and an outside vertex and then to each neighbor pair. Among these two-subsets adjacency requires disjointness by triangle-freeness. Each needs three neighbors among the subsets and there are exactly three disjoint choices. Hence every permutation of the five neighbors extends to an automorphism fixing $o$. This contradicts invariance of the class of an edge at $o$.
\end{proof}

The two obstructions have different hypotheses. Symmetry alone precludes the ordered relation $\varnothing\in\{\varnothing\}$. The second argument rules out equality of a rigid quotient even if no bound is put on the width of membership.

\section{Recovering an incidence matrix}\label{sec:matrix}

Throughout, inputs are nonempty simple graphs. We use one syntactic convention repeatedly. If a $k$-name predicate is applied to a list of variables, keep the names of its actual free arguments and rebind any remaining names locally. This follows by renaming bound variables from the inside of each scope, or by induction tracking the currently live free slots of each subformula. Identified argument slots only decrease the number of live names. No terms for choice functions or canonical representatives are allowed. When indices are represented by equivalence classes, every equality and distinctness test at the index level uses the interpreted equivalence relation.

We use the matching construction of Michael Albert described in \cite[Section~3]{ezl}. For a square binary matrix $M$ double every row and column into a pair with bits $0,1$. On each side join just the two members of each pair. Across sides join bits $i,j$ when $i+j=M(x,y)$ in the two-element field. Forget all labels. Call this graph $G(M)$.

\begin{lemma}[Support and recovery]\label{lem:support}

Assume at least four indices per side. Write $N(x)$ for the support of an index $x$. On each side require the following conditions on supports, the sets of opposite indices carrying ones.

\begin{itemize}
\item Four or fewer supports miss at least three common positions.
\item Against at most three other indices, each support has a private point, an element outside the union of the other supports. Against one other index it has at least three private points.
\item For any two indices there are two distinct indices on their side whose supports are both disjoint from the union of the initial supports.
\end{itemize}

Then $G(M)$ is triangle-free, of diameter two and chromatic number four, and realizes every triangle-free extension by one vertex over at most three specified vertices. We call this last property the 3-extension property. The degree is the number of opposite indices plus one. Five names recover the two sides up to exchange, global bit equality and the original incidence relation between indices. All such graphs agree on all four-name sentences.

\end{lemma}
\begin{proof} A matched pair has disjoint neighborhoods. Opposite nonneighbors have exactly two common neighbors, their mates. Different indices on one side have at least three common neighbors, using common zeros for equal bits and private points for unequal bits. This gives the distance and degree assertions. Two separate palettes suffice for four colors. With three colors, two row pairs would use the same palette. Order both by color. Each column pair shares a color with that palette, forcing identical matchings in the new orders. The rows would be equal or complementary, contrary to the two support bounds. This argument already gives a finite obstruction by taking four rows and columns witnessing agreement and disagreement for every pair of those rows.

For extension, prescribe adjacency to an independent subset. If desired vertices occur on both sides, take a desired opposite pair. With a third desired vertex use the mate of the vertex alone on its side. A third unwanted vertex cannot block both mates since their only common neighbors are the original pair. If it is itself one mate use the other.

If all desired vertices are on one side and at least one is desired, first suppose no whole matched pair is unwanted. Take a fresh opposite index. The constraints from the first side prescribe up to three entries up to simultaneous complement. A pair with just one desired member imposes one consistent condition. Realize a constant pattern by common zeros and any other by a private point, complementing if necessary. For three distinct constraints no index is forbidden on the opposite side, and with fewer the margins allow avoiding the specified opposite indices. If a whole matched pair is unwanted, there is room for just one desired vertex. If that vertex lies on the side of the pair, use its mate. If it lies opposite, meet it from a fresh index on the side of the pair. With no desired vertices take a fresh pair on the more populated side and avoid at most one opposite vertex. This proves extension. Four-point extension fails. Require adjacency to both ends of an opposite-side nonedge and forbid the two mates, its only common neighbors. Lemma~\ref{lem:four} applies.

\par\smallskip\noindent\textit{Recovering the sides.} For recovery let $P(u,v)$ assert distinctness and three distinct common neighbors. This is exactly same side with different indices. Two steps of $P$ give the same-side relation. Failure of $P$ there means equality of indices.

For $P(u,v)$ let $C(u,v)$ consist of opposite indices where adjacency to a representative agrees for $u,v$. This is independent of representative. For differing bits it is the symmetric difference of supports, and for equal bits its complement. The former holds exactly if $C(u,v)$ is disjoint from another such class on the same side with a different unordered pair of indices. In fact take differing bits at the two indices supplied by the last hypothesis. Conversely two complements intersect by common zeros. A symmetric difference of a different pair meets the original complement at a private point of an index outside the original pair. For clarity, write $S$ for the same-side relation and $C(u,v,z)$ for the test
\[
 \neg S(u,z)\land\bigl(E(u,z)\leftrightarrow E(v,z)\bigr).
\]
In the disjointness formula we bind $u',v'$ with $S(u,u')\land P(u',v')$, exclude the two possible index matchings with $u,v$, and require
$\neg\exists z\,(C(u,v,z)\land C(u',v',z))$. This uses four endpoints and one test point. At a common index on the same side, bit equality is literal vertex equality.

For opposite $u,v$ consider the neighbors of $v$ having the bit and side of $u$. They select in that bit copy the support of $v$ for differing bits, its complement otherwise. Again the support case is equivalent to disjointness from such a set for the same $u$ and some $v'$ at a different index on the side of $v$. Indeed the last hypothesis supplies a disjoint support, common zeros rule out two complements, and a private point of a different support lies in the first complement. This recovers global bit equality. Incidence is adjacency for unequal bits and nonadjacency for equal bits. All the predicates use at most five names.
\end{proof}

\section{The Cayley construction and global comparison}\label{sec:cayley}
\begin{theorem}[Polynomial Cayley realization]\label{th:1}
Every finite simple graph $X$ on $n\ge1$ vertices has a realization $G$ of order $O(n^8)$ on an elementary abelian 2-group. It is vertex-transitive, regular, triangle-free, of diameter two and chromatic number four, with the 3-extension property. At \emph{every} vertex a fixed interpretation reads $X$ with four names plus the vertex variable. The vertex may be chosen arbitrarily. Thus each four-name sentence on $X$ has a five-name translation with an absolute additive increase in quantifier rank. All the outputs have identical four-name theory.
\end{theorem}
\begin{proof}
\textit{The labels.} Make a bipartite graph $R$ with three principal vertices $U_x,V_x,W_x$ for each $x$. Connect $U,V$ in that triple by paths of lengths 1 and 5, $U,W$ by paths of lengths 1 and 3, and $V,W$ by a path of length 2. All interiors are private. For $x\sim y$ add $U_xV_y$ in both orientations of the input edge. Put $U$ on the left and $V,W$ on the right and extend along paths. There are $m=10n$ vertices. The principal vertices are exactly those of degree at least three. They have respective incident pairs of long lengths $(3,5),(2,5),(2,3)$ with degree-two interiors. Length five matches $U$ to $V$. Read adjacency on the $U$ vertices by incidence to the matched $V$ of the other, excluding equality. These tests use four names. All path tests start and finish at principal vertices. A walk without immediate reversal can keep the target and the previous, current and next vertices, with degree tests local. Each interior forces the onward step. This also proves $\operatorname{Aut}(R)\simeq\operatorname{Aut}(X)$, since every path interior is forced by its endpoints and length.

Use an elementary abelian $2$-group $B$ of order $q\ge64$ and distinct nonzero labels $b_i$ for the vertices of $R$. Put
\[
D=\{b_i:i\in R\}\ \cup\ \{b_i+b_j:ij\in E(R)\}.
\]
Require that all the displayed entries be distinct and that the only triples of distinct entries of $D$ summing to zero are the endpoints of an edge together with their sum. For a small choice take two binary spaces of dimension $1+\lceil\log_2 m\rceil$ and their direct sum. Label each part injectively by vectors in its own space with first bit one. The leading bits of entries are $10,01,11$. A zero triple needs one of each, and projection to the two spaces forces the endpoints. Here $q\le16m^2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,principal/.style={circle,fill=ink,text=white,font=\small,inner sep=2.7pt},internal/.style={circle,fill=sea,inner sep=1.75pt},every path/.style={line width=.8pt}]
\node[principal] (u) at (0,0) {$U_x$};
\node[principal] (v) at (4,0) {$V_x$};
\node[principal] (w) at (1.6,-1.6) {$W_x$};
\draw[ink] (u)--(v) (u)--(w);
\draw[sea] (u)--(.45,.83) node[internal]{}--(1.45,1.15) node[internal]{}--(2.55,1.15) node[internal]{}--(3.55,.83) node[internal]{}--(v);
\draw[sea] (u)--(-.25,-1.15) node[internal]{}--(.48,-1.94) node[internal]{}--(w);
\draw[sea] (w)--(3.1,-1.45) node[internal]{}--(v);
\node[above,ink] at (2,1.18) {\small length 5};
\node[below,ink] at (.06,-2) {\small length 3};
\node[below,ink] at (3.33,-1.53) {\small length 2};
\node[principal] (uy) at (8,0) {$U_y$};
\node[principal] (vy) at (8,-1.6) {$V_y$};
\draw[rust,dashed] (v)--(uy) (u) -- (-1,0) -- (-1,-2.8) -- (8,-2.8) -- (vy);
\end{tikzpicture}
\caption{The three principal vertices for $x$ are distinguished by their incident long paths. Dashed edges encode $x\sim y$. Only two principal vertices of the block for $y$ are shown.}
\label{fig:labels}
\end{figure}

\textit{The matrix.} Use indices $A=B^4$. Write $\delta(t)=(t,t,t,t)$. Set $M(x,y)=1$ if $x+y$ is axial (at most one nonzero coordinate) or is $\delta(d)=(d,d,d,d)$ for $d\in D$. Write vertices as $(x,s,i)$ with index $x$, side $s$ and bit $i$. The matching graph $G(M)$ has order $4q^4$ and degree $q^4+1$. Its connection set consists of $(0,0,1)$ and the elements $(a,1,M(0,a))$ for all $a\in B^4$. Its adjacency depends only on differences in $A\times\mathbb F_2^2$, proving the Cayley assertion.

Each support lies on five lines, containing all four axial lines through its center. Any four of the five directions are independent, meaning that a zero sum using each at most once is trivial. Inspect a coordinate missed by the axes if the diagonal occurs. Against three other indices some axial line through a given index contains none of their centers. It loses at most 15 points to their supports. Each line in one of the five directions meets a line of direction $(t,t,0,0)$ in at most one point. Four supports therefore leave at least $q-20$ available points on that line. To find a center whose support is disjoint from two given supports, choose its coordinates so that after adding either center the four coordinates are nonzero and pairwise distinct. At each step at most eight values are forbidden. There are at least two choices of center. Such differences cannot be sums of two permitted steps, since two axial steps leave zeros and a diagonal plus an axial step leaves three equal entries. Two diagonal steps have equal entries in all coordinates. This proves all support hypotheses. The same arguments work for infinite $B$. For the free choice of labels on any input take $B$ to consist of finite subsets of $V(R)$ under symmetric difference and $b_i=\{i\}$. A zero triple has even multiplicity at every label. Three pair entries could only form a triangle in $R$, which is bipartite. The remaining possibility is an edge with its two endpoints. Equivalently, add a cone vertex $*$ to $R$ and use the basis vectors $e_i+e_*$ of the even-weight space. The edge sums of this cone give exactly $D$ in that basis. Thus this choice also works for infinite inputs, including definable classes.

\textit{Polarity.} After Lemma~\ref{lem:support}, relate two indices on a side, allowing equality, by $J$ if they have three distinct common opposite indices of incidence. Then
\[
M(x,y)=1\quad\Longrightarrow\quad J(x,y)
\quad\Longrightarrow\quad x+y\text{ lies on an axis or the full diagonal}.
\]
The first implication holds on axial lines, and at equality. For a diagonal step $d$ take a zero triple $d,a,b$, possible since $R$ has no isolates. Offsets $0,\delta(d),\delta(a),\delta(b)$ give four common indices. Outside the five directions, independence gives at most one decomposition into two allowed steps up to exchange, proving the other implication.

An opposite pair represents the same index precisely if every neighbor of the second under incidence is $J$-related to the first. This holds at equality. Outside the five directions use the second index itself to refute it. For nonzero differences on one direction move from the second index along a different axial direction, giving a difference outside all five. This recovers equality across sides. To test $M$ on two arbitrary representatives, replace one by an existentially quantified representative of the same index opposite the other, and test incidence there. The quotient has four representatives per index. Three common indices cost five names, using quotient inequality.

\textit{Reading the diagonal.} In the loopless part of $M$ each clique through a pair lies on one line by independence of three directions. An axial pair extends to a clique of five. At an origin $p$ the diagonal neighbors have induced graph on $D$ joining entries whose sum belongs to $D$. By the triple condition this is $R$ with a new vertex on each edge joined to both ends while retaining that edge. Its clique number is three by bipartiteness. Hence a diagonal pair cannot extend to a clique of five. This separates axial from diagonal pairs with five names. Within the diagonal neighborhood original labels have degree at least four, added labels degree two. Keep vertices of degree at least three, giving $R$, and then read $X$ as above. The cliques here are tested on indices, with pairwise index inequalities. All degree and walk tests use at most four names besides $p$, and atomic matrix tests can locally rebind $p$ when unused. Quantify $p$ once for sentences. Each input variable takes one representative. Each quantifier adds a parallel domain test and each atom is replaced by a fixed formula. Thus rank increases by at most a constant including the single origin quantifier.
\end{proof}

\begin{theorem}[Global recovery with five names]\label{th:2}
For the polynomial and free constructions, including the free construction on infinite inputs, there is a parameter-free interpretation on ordered pairs whose domain, equality and adjacency all have width at most five. Its elements are invariant under every translation. The sentence translation of \thm{1} uses the local copy to avoid paying two names per quantified input.
\end{theorem}
\begin{proof}
Use pairs $(x,y)$ in which $y$ represents a $U$ label at $x$. On arbitrary diagonal pairs compare displacements. Let $A_0$ be axial adjacency or equality, and $D_0$ diagonal adjacency, excluding equality. Start $Q_0(x,y,u,v)$ with equality of the ordered pairs of indices. Define
\[
Q_{i+1}(x,y,u,v)=
\exists z\,\big(A_0(x,z)\land
\exists w\,(A_0(y,w)\land D_0(z,w)\land Q_i(z,w,u,v))\big).
\]
Here both input pairs are assumed diagonal. The displayed formula is written with fresh letters for readability. Its literal five-name version is
\[
 \exists z\,\big(\Ax(x,z)\land
 \exists x\,(\Ax(y,x)\land \Di(z,x)\land Q_i(z,x,u,v))\big),
\]
where $\Ax=A_0$ and $\Di=D_0$. Inside the recursive call the name $y$ is again available. All occurrences of $x$ in the inner conjunction use the new value, including the second argument of $Q_i$. Thus five names suffice. Each step preserves displacement since a sum of two axial steps cannot be a nonzero diagonal. Conversely equal displacements connect in four such steps, translating both entries one coordinate at a time. Hence $Q_4$ gives the equality test. To express adjacency take a representative $w$ at $x$ of the displacement of $(u,v)$ and apply the local adjacency test to $y,w$ at $x$. These are five names. Translations preserve displacements and every label occurs everywhere. Restricting the domain to actual graph edges changes none of this. For each represented label, the endpoint with the required index, opposite side and opposite bit is adjacent to the given starting vertex. Reversal preserves the displacement, so the resulting interpretation is on unordered edges.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.2cm,y=1.38cm,pt/.style={circle,fill=ink,inner sep=2pt},font=\small]
\foreach \i in {0,1,2,3}{
 \pgfmathtruncatemacro{\j}{\i+1}
 \draw[ink,thick,-{Stealth}] (\i+.035,0)--node[below] {$e_{\j}$} (\j-.035,0);
 \draw[ink,thick,-{Stealth}] (\i+.035,1)--node[above] {$e_{\j}$} (\j-.035,1);
}
\foreach \i in {0,...,4}{
 \draw[sea,line width=1.1pt] (\i,0)--node[right] {$\delta(d)$}(\i,1);
 \node[pt] at (\i,0){}; \node[pt] at (\i,1){};
}
\node[left] at (0,0) {$x$}; \node[left] at (0,1) {$y$};
\node[below right] at (4,0) {$u$}; \node[above right] at (4,1) {$v$};
\end{tikzpicture}
\caption{Parallel transport in the index quotient. Write $u+x=e_1+\cdots+e_4$ with $e_j$ supported in coordinate $j$. Within a step the two axial moves must coincide because their difference is diagonal. Zero moves are allowed.}
\label{fig:transport}
\end{figure}

\section{Membership on edge orbits}\label{sec:sets}
We prove \thm{main}. In each of the three cases the construction starts with a collection $I$ of points. The points are treated as atoms. No relation of membership between two points is given.

\subsection{One coding convention in three settings}
Use a three-sorted language of points, collections of points and binary relations on points, with equality and the two application relations. We use the following choices of sorts.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Points $I$ & Collections & Binary relations & Target\\
\midrule
All sets & All sets of points & All sets of pairs & $V$\\
A set of size $\kappa$ & All subsets & All relations & $H_{\kappa^+}$\\
$\N$ & Finite subsets & Finite relations & $\HF$\\
\bottomrule
\end{tabular}
\end{center}
In the middle row $\kappa$ is infinite and we work in ZFC. Here $H_{\kappa^+}$ consists of the sets $x$ for which the transitive closure of $\{x\}$ has size at most $\kappa$. In the last row the point sort is infinite even though each individual code will be finite.

\begin{definition}\label{def:code}
A \emph{code} is a triple $(U,E,r)$ with $E\subseteq U^2$ and $r\in U$. Write $aEb$ when $a$ is a child of $b$. Require the following.
\begin{enumerate}[label=\upshape(\alph*)]
\item Every nonempty subset of $U$ has an $E$-minimal member.
\item Distinct points of $U$ have distinct sets of children.
\item Every subset of $U$ containing $r$ and closed under children equals $U$.
\item A binary relation witnesses an injection $U\to I\setminus U$.
\end{enumerate}
\end{definition}
These are formulas of the three-sorted language. In (d) one asks for a relation functional and injective on $U$, with domain $U$ and range disjoint from $U$. This makes sense even when $I$ is a proper class. In every row all subsets of an allowed $U$ are available. For $s\in U$, the descendants of $s$, including $s$, are exactly the points belonging to every child-closed subset of $U$ containing $s$. Restriction to these descendants with root $s$ gives another code. In particular the witness in (d) restricts to a witness for the smaller domain.

\begin{lemma}[Collapse and extension]\label{lem:collapse}
The value of a code is the value of its root under the recursion
\[
 c(b)=\{c(a):aEb\}.
\]
The values are precisely the objects of the indicated target. Equality of values is rooted isomorphism, and membership is rooted isomorphism with the descendant code at some child of the other root. Every rooted isomorphism of codes extends on the point sort to a permutation preserving the available collections and relations in both directions.
\end{lemma}
\begin{proof}
Condition (a) gives well-founded recursion on the set $U$. If $c(b)=c(b')$, induction on the common rank shows that every child of either has an equal child of the other, as points, because the corresponding values have smaller rank. Condition (b) yields $b=b'$. By (c) the vertices reachable by finite descent from $r$ form all of $U$. Hence the image under $c$ is precisely the transitive closure of $\{c(r)\}$. This proves the assertions about equality and membership, in particular for codes on overlapping domains. A rooted isomorphism is witnessed by a binary relation on the point sort.

Conversely, copy the transitive closure of $\{x\}$ with membership and root $x$ into $I$. In the first row use the elements themselves, and choose a disjoint copy of this set by pairing each point with a fixed tag of sufficiently high rank. In the second row put the copy in one of two disjoint parts of size $\kappa$ and use the other for (d). In the third row use a finite initial interval and a fresh interval of the same length. The size bounds in the opposite direction follow from the collapse.

For a bijection $f:U\to U'$ in the first or third row, take a fresh copy of $U$ disjoint from both domains. First swap $U$ with the copy, then swap the copy with $U'$ according to $f$. The composite agrees with $f$ even when the original domains overlap. It is supported on a set, finite in the last row. In the middle row (d) implies that $|I\setminus U|=\kappa$, since $|I|\le 2|I\setminus U|$ and $\kappa$ is infinite. Match the two complements to extend $f$. This is the reason for (d). Without spare points, one domain might exhaust $I$ and the other fail to do so. Each permutation constructed above acts by direct image on the other sorts.
\end{proof}

\begin{example}\label{ex:small}
Let $U=\{a,b,c\}$, $r=c$ and $E=\{(a,b),(a,c),(b,c)\}$. The successive values are $\varnothing$, $\{\varnothing\}$ and $\{\varnothing,\{\varnothing\}\}$. The first value belongs both to the second and to the third. This code uses only one vertex for the empty set. Using two distinct childless vertices would violate extensionality. For a membership test one may present the second value on an entirely different domain, as in Figure~\ref{fig:codes}.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.13cm,y=1.08cm,
 p/.style={circle,draw=ink,fill=ink!4,minimum size=7mm,inner sep=1pt},
 ar/.style={-{Stealth[length=2.3mm]},ink,thick},
 eq/.style={dashed,sea,thick}]
\node[p] (a) at (0,0) {$a$};
\node[p] (b) at (0,1.15) {$b$};
\node[p,fill=ink,text=white] (c) at (0,2.30) {$c$};
\draw[ar] (a)--(b); \draw[ar] (b)--(c);
\draw[ar] (a) to[bend left=57] (c);
\node[p] (a2) at (4,0) {$a'$};
\node[p,fill=ink,text=white] (b2) at (4,1.15) {$b'$};
\draw[ar] (a2)--(b2);
\draw[eq] (a) -- (a2); \draw[eq] (b)--(b2);
\node[sea,font=\small,fill=white] at (2,.575) {rooted isomorphism};
\node[anchor=west,font=\small] at (4.55,1.15) {$\{\varnothing\}$};
\node[anchor=west,font=\small] at (4.55,0) {$\varnothing$};
\node[anchor=west,font=\small] at (.6,2.30) {$\{\varnothing,\{\varnothing\}\}$};
\end{tikzpicture}
\caption{Solid arrows go from child to parent. The right code is isomorphic to the restriction of the left code to the descendants of $b$, one of the children of $c$. The dashed correspondence witnesses membership, even when the two point domains are disjoint.}
\label{fig:codes}
\end{figure}

\subsection{Finite assignments in a graph}
Introduce a disjoint kind of leaf for each sort. Use all finite ordered binary trees over these leaves, including the leaves. Give an internal tree the color \emph{positive} in exactly the following two cases, using the indicated leaf sorts.
\[
 (a,U)\quad(a\in U),\qquad
 ((a,b),W)\quad((a,b)\in W).
\]
Give all remaining internal trees a fifth color. We next make a simple graph $X$ whose core contains these trees. For each projection to a child make a length-three path from the parent tree to that child with two new private interior vertices. Use four further colors for the two positions on each of the left and right paths. A repeated child still uses two private paths.

To eliminate the nine colors, number them from one to nine in the preceding order, with left paths before right paths and parent positions before child positions. At every core vertex of color $j$ attach three otherwise disjoint pendant paths of lengths $1,2,j+2$. Only the core has degree at least three. A pendant path test starts at the given vertex, ends at a vertex of degree one and has interiors of degree two with immediate reversals forbidden. The test uses at most four names by following the path with previous, current and next positions, locally rebinding names for degree tests. Each path starting in the required way is forced after entering its interior. The colored length-three paths therefore recover the two projections $\mathsf L,\mathsf R$ by four-name predicates. Every point permutation from Lemma~\ref{lem:collapse} acts on $X$ by transporting all data and then all path positions.

\begin{lemma}[Assignments]\label{lem:assign}
Represent a code by the single tree $((U,E),r)$. Every formula of the three-sorted language evaluated on the components of at most two free codes gives a four-name graph formula on those code trees. This includes a test for validity of the trees as codes.
\end{lemma}
\begin{proof}
Store an assignment in a tree, with each variable at a fixed address. Paths of projections to given addresses are binary predicates using three names apart from the local definitions of the projections. For a term $s$ obtained by reading addresses and forming pairs, write $V_s(a,z)$ for its evaluation at assignment $a$. Use the address tests at leaves and the recursion
\[
\begin{split}
 V_{(s,t)}(a,z)\ \longleftrightarrow\
 &\exists u\,(\mathsf L(z,u)\land V_s(a,u))\\
 {}\land{}&\exists u\,(\mathsf R(z,u)\land V_t(a,u)).
\end{split}
\]
The uniqueness of a tree with specified projections proves the assertion by induction. Test equality by a common value and test application by positivity of the corresponding pair or nested pair. To quantify a new leaf, ask for a tree with the old assignment as right child and a leaf of the required sort as left child. Test the body at the new tree. The old assignment name may be rebound inside the body. This is an induction on syntax with at most four live names.

Check the shape and leaf sorts of a proposed code by the projection tests. With one free code start directly at its tree. With two, quantify their ordered pair tree and test its two projections in separate conjuncts. For sentences start with an arbitrary point leaf as unused tail. Thus the depth of an assignment tree is unbounded over formulas but the number of names is fixed.
\end{proof}

\subsection{From a local copy to arbitrary edges}
Apply the free construction in \sect{cayley} to $X$. Even when the point sort is a proper class, every vertex is coded by a set. The binary space consists of finite subsets of the tagged labels. All choices in the support arguments avoid finite lists and require no global choice. The two palettes are defined explicitly and the obstruction to three colors uses finitely many vertices.

For an actual graph edge let $(x,y)$ denote the indices of the two endpoints in either order. Require that $y$ be the $U$-type label in the copy based at $x$ corresponding to a valid code tree $t$. Here $U$-type refers to the principal position $U_t$ of \sect{cayley}. In coordinates this says
\[
 y=x+\delta(b_{U_t}).
\]
It is a symmetric condition, since $x+y=y+x$. Testing it uses one origin and the four-name local formula. At each vertex the indicated index step with side and bit both changed is an actual graph edge. This gives the required surjection at every vertex.

\begin{proof}[Completion of the proof of \thm{main}]
Translate a set formula by Lemma~\ref{lem:collapse}, replacing each quantifier by a quantifier over valid triples. Use Lemma~\ref{lem:assign} for the resulting local formula. With two free edges of indices $(x,y),(u,v)$ and local predicate $P_x$, the global test on the domain is
\[
 \exists w\,\bigl(\Di(x,w)\land Q_4(x,w,u,v)\land P_x(y,w)\bigr).
\]
Here $Q_4$ is the transport relation of \thm{2}. It says $x+w=u+v$ on diagonal pairs. The test $P_x(y,w)$ can locally rebind $u,v$. All five symbols are graph vertex variables, using representatives of indices. Domain tests for the two actual edges are separate conjuncts. For one free code use the local test alone, and for sentences bind an arbitrary origin. Conversely the class graph and its adjacency have parameter-free set-theoretic definitions, so each graph sentence translates back into set theory.

An automorphism preserves the interpreted membership structure. That structure is transitive and well founded, so set induction and extensionality show that the induced action fixes every represented set. Conversely, equal values give a rooted isomorphism. Extend it as in Lemma~\ref{lem:collapse} and transport the trees and private vertices. The induced permutation of binary labels acts on finite subsets and hence on the Cayley graph, carrying the first edge displacement to the second. A translation matches the chosen initial endpoints. The terminal endpoints now coincide too, since the index displacement, side change and bit change are prescribed. This proves the orbit assertion.

In the middle row the number of leaves is $2^\kappa$. Finite trees, tags, finite subsets and fixed finite products preserve this infinite cardinal. The target contains every subset of $\kappa$, so the upper bound is optimal. A quotient of fixed finite tuples from an infinite graph of order $\lambda$ has size at most $\lambda$ in ZFC. In the last row every vertex has a decidable finite description, using canonical finite lists for sets and relations. All path tags, projections, sums and edges are decidable on these descriptions. Enumerating valid descriptions without repetitions gives a computable presentation. No finite graph has an infinite quotient of fixed finite tuples.
\end{proof}

\begin{corollary}[Sharpness on the given domain]
Even with validity promised, neither equality nor membership of two represented sets can be tested with four names.
\end{corollary}
\begin{proof}
For steps $a,b$ of any two codes take a row of bit zero at index zero with a column of bit one at index $a$, and a row of bit zero at $t$ with a column of bit one at $t+b$. Choose $t$ so that both $t+a$ and $t+b$ have four distinct nonzero coordinates, as in \thm{1}. The two cross entries vanish and the same-side indices differ. Thus exactly two disjoint edges occur even for a repeated code. Apply Lemma~\ref{lem:four}. Both tests take both truth values on this diagram.
\end{proof}

\begin{corollary}
The computable graph of \thm{main}(iii) has five-name and full theories of exactly the degree of true first-order arithmetic.
\end{corollary}
\begin{proof}
In $\HF$ the transitive sets of transitive sets linearly ordered by membership are exactly the finite ordinals. Bijections witnessing sums by tagged disjoint unions and products by Cartesian products are available since they are finite. Arithmetic therefore translates into the five-name theory. Conversely the computable adjacency relation is arithmetically definable via finite calculation histories. Replacing atoms translates full graph truth into arithmetic truth.
\end{proof}

\section{Symmetry and isomorphism}\label{sec:sym}
\begin{theorem}[Exact symmetry and the cost of equivariance]\label{th:3}
For a finite input $X$ of order $n\ge 1$ and $m=10n$, use the free binary space on $m$ labels or its quotient by the span of the all-ones word. Then
\[
\operatorname{Aut}(G)\simeq
\big(B^4\rtimes(S_4\times\operatorname{Aut}(X))\big)\times C_2^2.
\]
Isomorphisms of inputs lift functorially and graph isomorphism is reflected. The folded space has dimension $m-1$, least possible for distinct vector labels permitting \textbf{every} permutation of the $m$ labels to extend linearly.
\end{theorem}
\begin{proof}
Neither space has a relation on at most six distinct labels since $m\ge10$. A zero triple of entries thus has even multiplicity at every label. Besides an edge with its endpoints the only possibility would be three edges forming a triangle. This proves the triple condition.

An automorphism induces an automorphism of $M$ and independent global permutations of sides and bits by Lemma~\ref{lem:support} and polarity. Conversely those choices act and determine it. The axial graph is the Hamming graph. We recall the coordinate argument for its automorphisms, cf.~\cite{mz}. Its maximal cliques are coordinate lines. Parallelism is generated by relating lines containing opposite edges of induced quadrilaterals. Indeed such squares alternate two coordinates by coordinate cancellation and absence of chords, and parallel lines can be connected by changing the other coordinates successively. After translation and permuting axes an automorphism acts by four bijections $f_j$ fixing zero, one per coordinate, because changing other coordinates preserves the given output coordinate. Diagonal adjacency forces
\[
f_j(t+d)+f_j(t)
\]
to agree for all $j$ and all $t$ for each $d\in D$, by varying the coordinates independently. As $f_j(0)=0$, these increments at $t=0$ already give common values on $D$. Telescoping along a sum of elements of $D$ now gives a common value on the sum, and the same increment at any starting point. Since $D$ spans, the four maps are one linear bijection preserving $D$. Its restriction to the link recovers a permutation of the original labels preserving $R$. Conversely all such permutations act, including on the folded space. This proves the formula. Relabeling acts on all the path positions and the two spaces compatibly with composition.

For the bound, a nonempty proper subset summing to zero could be transposed at one inside and one outside label. Adding the two relations would identify distinct vectors. Only the full relation can survive. This proves the claimed minimum under the stated full permutation hypothesis. Even just equivariance on empty $n$-vertex inputs forces dimension at least $n-1$ by the same argument on the $U$ labels. These are bounds for linear label actions.
\end{proof}

\begin{theorem}[Distributions of small graphs]\label{th:4}
For the polynomial version choose injections on the two parts uniformly and independently. The resulting laws on isomorphism types coincide for isomorphic inputs and have disjoint supports for nonisomorphic inputs. In fact \textbf{every} graph in the support decodes the original type.
\end{theorem}
\begin{proof}
Relabeling an input bijects the two sets of injections while preserving the labeled matrix after transport of the injections. Conversely \thm{2} recovers the input type from any output. This gives the dichotomy even between different orders. The assertion concerns the entire law. It supplies no efficient deterministic comparison of laws.
\end{proof}

\begin{corollary}\label{cor:continuous}
On countably infinite labeled graphs, the free construction gives a continuous reduction of graph isomorphism to isomorphism of countable members of $\cG$.
\end{corollary}
\begin{proof}
Write $F(X)$ for the free realization. Enumerate, independently of $X$, finite subsets of the ten tagged copies of $\N$, quadruples of these subsets and the two bits. A question about a specified edge is determined by fixed tags and at most one input adjacency. In the product topology this gives continuity. An input isomorphism acts on every tag, and \thm{2} reflects isomorphism.
\end{proof}
This refines the target class in the setting of Clemens \cite{clemens} and Clemens, Coskey and Potter \cite{ccp}. We assert a reduction with range contained in this class. We do not need a claim about the descriptive complexity of the class itself.

\section{Finite satisfiability and automatic presentations}\label{sec:logic}
\begin{theorem}[Finite satisfiability]\label{th:5}
Consider finite Cayley graphs on elementary abelian 2-groups with triangle-freeness, diameter two, chromatic number four and the 3-extension property. Satisfiability is decidable at width four and computably enumerable complete at width five. The lower bound holds even with the promise that a positive instance has a model of the form constructed in \thm{1} and a negative instance has no finite graph model whatsoever. Positive instances admit models of order $2^{8r+2}$ for some positive integer $r$. The polynomial bound in \thm{1} is relative to the encoded graph order. It gives no computable small-model bound in the length of the sentence.
\end{theorem}
\begin{proof}
Four names admit the elimination of Lemma~\ref{lem:four} on the entire class. The class is nonempty. Finite enumeration gives the upper bound even if the ambient group is forgotten, by trying finite connection sets. For hardness we give the translation, keeping track of width. For comparison, the operations of union, composition and difference on one arbitrary binary relation already lead to undecidability of finite satisfiability \cite[Theorem~7]{tan}. Composition there uses three variables. Our restriction is on the host graph.

Represent a blank-start deterministic machine with a one-sided tape by a finite strict linear order indexing both times and positions. The left boundary blocks leftward moves, halting is absorbing, and a rightward exit in a nonfinal row is forbidden. Require a nonempty order. Use binary predicates for symbols, including versions with a state marking the head. Require a unique cell label per pair, one head per row, the blank initial row with the initial head at the least position and halting in the last row. At time $t$ and position $x$ the label at the next time is prescribed by the current left, center and right labels, using boundary markers at missing neighbors. Write one implication per local triple according to the transition rule. The center determines any write and a neighboring head can move in. Successor uses three names. A test of the left label has form
\[
\exists y\,(\operatorname{Succ}(y,x)\land P(t,y)).
\]
Test the right label and next-time label in separate subformulas, rebinding unused names. All conditions use four names. A finite model is a genuine halting computation by induction. Conversely any halting run fits by extending the order and padding at halt.

To encode any finite binary vocabulary in a simple graph use one color for the domain, and for each predicate two private colors for the two internal positions of a length-three path from the first argument to the second for every true pair. A loop uses a triangle. Give each core color a distinct positive number $j$ and attach to every core vertex of that color pendant paths of lengths $1,2,j+2$. Core vertices have degree at least three. Read the paths by nonreversing walks through degree-two vertices ending at degree one. Four names suffice as in \thm{1}. Read a predicate by the two internal colored witnesses. Require a nonempty domain and relativize all quantifiers. On any graph the tests define a structure and on the constructed graph they recover the intended one.

Use \thm{1} at an existentially bound origin. Guard the local domain by nonemptiness, equality being an equivalence, and adjacency being symmetric, irreflexive and invariant on equivalent representatives. These checks use at most four names besides the origin. Thus every finite graph satisfying the translation yields a finite model of the tableau, even for malformed inputs. For the other direction use \thm{1} with the specified equal dimensions of the two spaces, so that $q=2^{2r}$. The standard halting reduction proves the assertion.
\end{proof}

\begin{theorem}[Weak monadic logic and automatic presentations]\label{th:6}
Write $F(X)$ for the free-label construction of \thm{3}, with the binary space consisting of \textbf{finite} subsets, for finite or countable $X$. There are uniform effective translations
\[
\mathrm{FO}^4(X)\ \longrightarrow\ \mathrm{FO}^5(F(X)),
\qquad
\mathrm{FO}(F(X))\ \longrightarrow\ \mathrm{WMSO}(X).
\]
Here $\mathrm{WMSO}$ denotes weak monadic second-order logic. Arrows preserve sentence truth and weak monadic logic quantifies only over finite subsets. If $X$ has an injective unary word-automatic presentation, $F(X)$ has an injective word-automatic presentation. In particular there is a single effectively presented family of countably infinite word-automatic vertex-transitive graphs of diameter two, chromatic number four and the 3-extension property, all with decidable theories, for which existence of a member satisfying a sentence is computably enumerable complete at width five and decidable at width four.
\end{theorem}
\begin{proof}
The first translation is \thm{1}. Each index in $R$ is an input vertex with one of ten tags. Every vector in the free space is represented by ten finite subsets of the input vertex set. Thus a graph vertex consists of forty finite sets and two bits. Addition is symmetric difference, tests of zero or equality are extensional, and membership in $D$ says singleton or pair at adjacent tagged positions. These are weak monadic formulas. Quantify sets and take finite disjunctions over bits, proving the second translation.

In a unary word presentation, possible input vertices are lengths and the input edge relation is recognized by a finite automaton reading two padded unary words synchronously. Store the forty sets as bit tracks indexed by length, including length zero, trimming trailing all-zero columns and using an initial symbol for the two bits. The support condition is regular by tracking the unary domain automaton. Equality, addition and testing for singletons are regular on zero-padded tracks. For a pair test, mark the two positions on auxiliary tracks, possibly at the same length with different tags. The corresponding unary prefixes can be supplied synchronously to the edge automaton, using a marker at length $j$ to end the prefix of length $j$. Equivalently guess the two padded unary words and check their end positions. Stop the simulated run when both words end. Finite-state projection forgets the auxiliary tracks. This proves automaticity. As in the automatic presentation theorem \cite[Corollary~3.2]{bg}, first-order theories are decidable uniformly here since regular languages are effectively closed under Boolean operations and padded projection, including removal of excess padding.

Take as inputs all nonempty finite graphs with countably many additional isolated vertices. They have uniform unary presentations by an initial segment and a tail. For the lower bound in \thm{5} restrict the graph interpretation of the tableau to the nonisolated vertices of the input. Every finite encoding there has no isolates and the restricted domain is always finite in this family. The same translation therefore gives the claimed hardness. Enumeration of presentations and uniform sentence decision give the upper bound. The infinite graphs have the symmetries and extension properties by the same line and support arguments.
\end{proof}

The last assertion concerns existence over a family even though each presentation admits effective sentence evaluation. Compare the different decision problems concerning colorability of automatic graphs in \cite{cha}. Here the chromatic number is fixed throughout.

\section{Degrees of satisfiability and truth}\label{sec:spectra}
We use the free realization $F$ and its two translations. Tests are sentences modulo agreement on a class, identified with the subsets of isomorphism types they accept. The Boolean algebra forgets which formulas present its elements. The two-cycle construction below adapts the factorial cycles with an enumeration-stage cutoff of \cite[Theorem~7.8]{ganz}. We distinguish the two coordinates by parity of the factorial index and use three-name distance tests before the Cayley interpretation. This gives a single bijection for all widths. Our classes are Cayley graphs and need no closure under taking subgraphs.

The following argument is a finite-type proof of the periodicity needed here. Compare the more general unary-function theorem of Gurevich and Shelah \cite{gs}.

\begin{lemma}[Uniform tail]

For every monadic second-order quantifier rank $r$ there is an effective $b(r)$ such that the cycles $C_{j!}$ for $j\ge b(r)$ have the same monadic rank-$r$ type.

\end{lemma}
\begin{proof} In a finite vocabulary with a fixed number of point and set names there are effectively boundedly many rank-$r$ types. At zero count the possible truth tables of atoms. At each successor retain the atomic table and the sets of possible preceding types after adding one point or one set. This recursive bound also proves the back-and-forth criterion by induction. Use only point membership as a set atom, expanding any set equality first.

For paths on $l$ vertices, $l\ge2$, name the two ends in order. Concatenation by one joining edge respects these types. Answer a point move in its piece and a set move in both pieces, retaining endpoints so the joining edge is respected. Thus successive path types under appending a fixed piece are eventually periodic. More explicitly extend by one new terminal vertex and move the endpoint name to it, an operation respecting the same types by the identical argument. If the bound on the number of types is $h$, the preperiod ends by $h+2$ and the period is at most $h$. For $j\ge h+3$, $j!$ exceeds the preperiod and is a multiple of the period. Closing the path by an edge between the two marked ends respects types.

\end{proof}

There are also effective three-name tests for a component of given diameter $d$ in unions of cycles. Ask for a vertex from which some point is at distance exactly $d$ and none is at distance $d+1$. Bounded distances use three names by composition, and in cycles every point has the same eccentricity. All lengths used below are even, so their diameters distinguish them.

\begin{theorem}[Isomorphic test algebras]\label{th:7}
For every computably enumerable degree there is a decidable isomorphism-closed class of finite graphs of the form $F(X)$ whose satisfiability has that degree at \textbf{each} width at least five and for unrestricted first-order logic. At widths up to four satisfiability is decidable. One bijection of isomorphism types between any two resulting classes identifies their test algebras simultaneously at every width.
\end{theorem}
\begin{proof}
Choose an infinite computably enumerable set $W$ of the desired degree, adjoining a computable infinite column if needed. Index a class by
\[
(i,s),\quad s>i\ge0,\qquad i\text{ listed in }W\text{ by stage }s.
\]
Use one graph per allowed point, the free realization of
\[
C_{(2i+5)!}\ \sqcup\ C_{(2s+4)!}.
\]
The two factorial indices have opposite parity. Distinct points give distinct types by recovery. Membership is decidable even on unlabeled candidates since the order $4\cdot 2^{40|X|}$ bounds both indices. Only bounded enumeration stages and finitely many isomorphism comparisons are needed.

At width five the diameter tests read any row $i$ and any individual point by conjunction. Conversely translate an arbitrary sentence to weak monadic logic, which on these finite inputs is ordinary monadic logic. At its translated rank use the tail lemma on both components. Disjoint union preserves the type by the piecewise strategy. Above an effective cutoff all large rows have the same answer everywhere, since $s>i$. Each earlier row has a constant tail and finitely many exceptional points. Thus the algebra is exactly the Boolean algebra generated by rows and singletons. Any bijection of nonempty rows and any bijections within corresponding rows preserve it, since every nonempty row is infinite. Below five the algebra is trivial by extension.

This description gives an oracle decision procedure. Evaluate on finite representative pairs of indices with each large index replaced by a fixed sufficiently large index of its parity, whether or not the pair is allowed. The all-large region is inhabited since $W$ is infinite. A specified small row has an inhabited tail exactly when its index belongs to $W$. Check the bounded exceptional points directly. The finitely many membership queries to $W$ can all be fixed before any answers. In the other direction row satisfiability reads $W$ by a single many-one reduction. This proves the degree assertion.
\end{proof}

\begin{theorem}[Individual countable graphs]\label{th:8}
For every set $A\subseteq\mathbb N$ there is a countably infinite elementary abelian Cayley graph with the 3-extension property, triangle-freeness, diameter two and chromatic number four whose five-variable theory and full first-order theory both have degree $\deg_T(A)$. Its four-variable theory is fixed and decidable. For computably enumerable $A$ the graph admits a computable presentation.
\end{theorem}
\begin{proof}
Let $X_A$ contain infinitely many disjoint copies of each $C_{(2j+4)!}$ and also infinitely many of $C_{(2j+5)!}$ exactly for $j\in A$, with no other components. Use $F(X_A)$. Diameter tests give the lower reduction.

For the upper bound translate to weak monadic logic, expand set equality extensionally and then fix the resulting rank $r$. Keep the finitely many lengths below the factorial-index cutoff, consulting $A$ there. Replace all remaining components by copies of a single sufficiently large background cycle. This preserves weak rank-$r$ truth. Pair components bijectively so paired ones have matching monadic types, and play in each pair. A finite-set move meets only finitely many components. In every pair with empty restriction answer it by the empty set. This is valid because adding an empty predicate preserves equivalence at the remaining rank by syntactic replacement of membership by falsity. In touched pairs the local games give finite responses since the components are finite. Point moves likewise respect the pairing.

The replacement has a finite list of finite component shapes, each repeated countably often. Its weak monadic theory is effectively decidable. For each shape take an infinite pure set of copy indices. A point is an index and a finite position tag. A finite subset is coded by one finite set of indices per position. This reduces the theory to finitely many pure infinite sorts with finite subset quantifiers. To see decision directly, partition unmarked elements of each sort by membership in the named sets, recording marked points separately. Recompute the rank after this translation. At remaining rank $t$ retain finite cell sizes truncated at $2^t$ and infinity separately. A point move consumes at most one unmarked element and retains the next threshold. A finite set splits a finite cell into two. For a saturated finite cell at least one part reaches $2^{t-1}$, and the same small counts or two saturated parts can be matched on any other saturated cell. An infinite cell leaves an infinite complement and allows any finite selected size. Membership choices on marked points are separate. These rules enumerate the possible successor records exactly at the next precision and atomic truth is available at rank zero. This proves decision and the upper reduction.

For enumerable $A$, list disjoint finite cycles in successive intervals, repeating all background and so far admitted lengths fairly. The interval of a given vertex is computably found since the list grows without bound. Finite subsets of ten tagged copies of this domain have computable equality and addition, and adjacency in the free realization is decidable on their canonical finite codes. This gives the last assertion.
\end{proof}

In both theorems the upper reductions can in fact be taken to be truth-table reductions. The cutoff determines a finite query list in advance, and for each possible list of answers the remaining test terminates. Together with Theorems~\ref{th:1}, \ref{th:2} and~\ref{th:5} this proves \thm{summary}.

\section{A linear construction for elementary maps}\label{sec:linear}

We turn to a different use of Lemma~\ref{lem:support}. The Cayley realization allows translations through every index. For the remaining model-theoretic and polynomial applications we instead want a fixed finite set of tags per vertex and a separate block of adjacency coordinates for each input bit. The graph $L(X)$ below is still 3-ECTF, regular, of diameter two and chromatic number four. It need not be vertex-transitive.

\subsection{The two marker sets}

We record the second matrix used below, including the proof to fix the interpretation on infinite structures. Each vertex of $X$ contributes 145 rows and 145 columns. One of each is a root and the others are indexed cyclically modulo 144. Inside each block put ones on ordinary pairs with
\[
j-i\in\{0,1,3,4,12,13,27,33\}.
\]
The root row marks four ordinary columns starting at zero with consecutive cyclic gaps $34,35,36,39$. The root column marks four rows with gaps $34,35,37,38$. Root-to-root entries are the adjacency matrix of $X$. Put zeros elsewhere. Write $L(X)$ for the matching graph.

The starting points of the three consecutive doubletons and two singletons divided by three are $0,1,4,9,11$. Their ten positive differences are distinct. Thus among ordinary translates only offsets $\pm1$ have three common ordinary entries, and every other nonzero offset gives at most two. Indeed differences within one of distinct multiples of three cannot coincide, and the distances are at most 33. Difference six occurs only for the two singletons. The same bounds hold reflected. Each marker set hits an ordinary translate at most once by spacing.

Lemma~\ref{lem:support} applies. For a root use its four markers. For an ordinary row against three others use $3+2+2<8$ unless both adjacent translates occur. Both miss the two singletons, which no further row contains together by uniqueness of difference six and marker spacing. Against one other there are at least three private entries. Four supports together cover at most 32 ordinary entries per block. To avoid both of two supports choose an ordinary row in any one block, excluding the four rows meeting its root column and at most $2\cdot8^2$ rows meeting either support at ordinary columns. These arguments apply on either side.

\subsection{Recognizing the roots}
In the recovered incidence structure relate distinct indices on one side by three common opposite indices. Among the neighbors of a root, each of the four markers is isolated for this relation. Two markers share only the root, and a marker and a neighboring root share at most one ordinary and one root index. An ordinary index has at most three isolated neighbors since the three doubletons are related within pairs. Four isolated neighbors, required distinct as indices, therefore define roots using five names, with isolation tested separately.

Remove root-to-root entries. The connected components are the blocks since consecutive translates intersect and both roots attach. Paths of length at most 289 suffice. Within a block and on one side, the relation of sharing at least three ordinary neighbors gives a cycle of length 144 on the ordinary positions. A root row has two markers at cycle distance 36. For a root column no single gap is 36, and any two consecutive gaps sum to more than 36. These bounded distances use three names with local substitutions. Root rows represent the vertices of $X$, with two representatives apiece. Read an edge by incidence to the root column in the second vertex's block. Every step uses five names. An isomorphism induces an input isomorphism, which conversely acts on blocks leaving all 580 tags unchanged.

\begin{lemma}[Elementary maps]\label{lem:elementary} For every elementary embedding $f:X\to Y$ the map $L(f)$ preserving tags is elementary. Every elementary embedding of lifts induces an elementary embedding of inputs. Moreover, for any $k\ge5$ the least quantifier rank distinguishing inputs in width $k$ and the corresponding rank on lifts differ by at most an absolute additive constant, with infinity allowed.

\end{lemma}
\begin{proof}
For fixed tags on free variables, translate any lift formula back. Atoms depend only on tags, equality and input adjacency. An existential is a disjunction of 580 ordinary existentials. This preserves rank and width and proves elementarity upwards. Conversely the fixed quotient definitions translate formulas including parameters, giving elementarity downwards. Their maximum depth adds only a constant along any branch since each representative occupies one variable and each quantifier gains a parallel domain test. This proves the rank assertion.
\end{proof}

\section{A single decidable pseudofinite theory}\label{sec:models}
A complete theory with infinite models is pseudofinite here if each finite fragment has a finite model. We give one in the pure graph language. We distinguish isomorphism from elementary embeddability, where the embedding preserves every first-order formula on tuples. Compare Peng on isomorphism spectra of complete theories \cite{peng}. Our construction gives both relations in one theory with finite approximations.

\begin{theorem}[A single theory with universal isomorphism]\label{th:9}
There is a decidable complete pseudofinite theory $T$ whose models are triangle-free of diameter two and chromatic number four with the 3-extension property. Finite fragments have finite regular models with those properties. On countable graphs $X$ on the natural numbers there is a continuous map $X\mapsto H_X\models T$ with
\[
H_X\cong H_Y\quad\Longleftrightarrow\quad X\cong Y.
\]
Thus isomorphism of countable models of $T$ has the full degree of countable graph isomorphism under Borel reductions. The reverse reduction is inclusion.
\end{theorem}
\begin{proof}
Build $C_X$ with a core containing the vertices of $X$ with their exact edges. Call these old. Add auxiliary core vertices in stages $j=0,1,\ldots$. At stage $j$ take one vertex for every tuple $(j,n,S,P)$ with $n\ge2$, $S$ a finite set of old vertices and $P$ a finite set of earlier auxiliary vertices. Join it precisely to $S$ and $P$ among the earlier vertices, and use no joins within its stage. Attach $n$ private leaves to that vertex. Attach countably infinitely many leaves to each old vertex. Leaves are indexed starting at zero. All data except the old edges are independent of $X$. Take $H_X=L(C_X)$ using the linear matrix on countable input. The whole countable domain admits a fixed enumeration, and each output edge depends on at most one input edge. This gives continuity for the product topology on labeled graphs.

An old vertex is recognized externally as a core vertex with infinitely many leaf neighbors. This condition is a countable type, and we make no assertion that a single formula defines it. Degree one defines leaves and degree at least two defines the core. Isomorphisms must preserve old vertices, and every input isomorphism extends recursively by applying it to the finite sets in the tags and keeping leaf indices fixed. The linear interpretation preserves and reflects isomorphism, proving the equivalence.

\textbf{Finite approximation.} For $r\ge1$ compare core vertices by their number of attached leaves truncated at $b=r+2$, counting infinity as $b$. Every finite pattern of edges and nonedges to previously specified core vertices is realized by infinitely many new vertices of each truncated color $2,\ldots,b$. Choose $n$ equal to that color, prescribe the positive old vertices in $S$ and the positive auxiliaries in $P$, and choose a later stage.

For the finite comparison structure take $N$ core vertices of each such color, with precisely the indicated finite leaf counts. Put independent fair edges in the core. The probability of missing any prescription on at most $r$ core vertices in any color is bounded by
\[
\sum_{a=0}^r (b-1)((b-1)N)^a 2^a(1-2^{-a})^{N-r}
\]
for $N>r$, by excluding the specified vertices from the candidates. This tends to zero. Hence finite structures exist meeting every such prescription with a fresh vertex.

In an $r$-round game retain every chosen core vertex and also the parent of every chosen leaf. Match their induced graph and truncated colors, and maintain the actual equalities and parent relation of the chosen leaves. Each move requires at most one new core vertex. The extension property just arranged supplies it. Small leaf counts match exactly, and the saturated count exceeds the total moves. Therefore these invariants maintain a partial isomorphism throughout. By induction on formulas all $C_X$ and a common finite approximation agree through rank $r$. The case $r=0$ is immediate.

The tag translation of the linear lift preserves rank, so all $H_X$ have the same complete theory $T$, with finite regular approximations for each rank. The finite prescriptions can be checked on finite graphs and the existence proof guarantees termination of a search at any given rank. This proves decidability. Every model of $T$ has the first-order distance, triangle and extension properties. A fixed finite obstruction to three colors in one $H_X$ is asserted by an existential sentence. Every finite subgraph of any model embeds into that same $H_X$ by its existential diagram, so compactness of four-coloring gives the upper bound.
\end{proof}

\begin{theorem}[Elementary embeddability and split symmetry]\label{th:10}
In this same theory,
\[
X\hookrightarrow_{\rm ind}Y
\quad\Longleftrightarrow\quad H_X\preccurlyeq_{\rm emb}H_Y,
\]
where the right side means there exists an elementary embedding. Lifts of input embeddings respect composition and identities. The restriction homomorphism $\operatorname{Aut}(H_X)\to\operatorname{Aut}(X)$ has a continuous group section in the pointwise convergence topologies. Elementary embeddability of countable models is a complete analytic quasi-order, and mutual elementary embeddability is a complete analytic equivalence relation.
\end{theorem}
\begin{proof}
Given an induced embedding, transport the stage tags recursively by taking images of their finite sets. Preserve leaf indices. This is an induced embedding of the expanded graphs preserving all actual leaf counts including infinity. For any finite starting tuple and any number $r$ of further rounds apply the preceding game including the starting parents. Increase the truncation threshold beyond the sum of the tuple length and $r$. The auxiliary vertices still realize every prescription over the finite retained core. Thus the tuple and its image have the same full type. Lemma~\ref{lem:elementary} lifts this embedding to $H_X\to H_Y$.

Conversely any elementary embedding descends through the linear interpretation to an elementary map $C_X\to C_Y$. Having at least $k$ leaf neighbors is first-order for each $k$. The conjunction over all $k$ need only be preserved one formula at a time. Thus old vertices map to old vertices and give an induced embedding. This procedure respects composition. For automorphisms the recursive lift is a section, continuous since each finite tag depends recursively on finitely many old vertices. Restriction is continuous too by choosing representatives of old vertices in the interpretation.

Finally elementary embeddability is analytic since a witnessing map is subject to countably many Borel formula checks. Louveau and Rosendal \cite[Theorem~3.1]{lr} give completeness for embeddability of countable combinatorial trees. An injective edge-preserving map between trees is induced, since any extra edge would close a cycle. Apply the displayed continuous reduction. Taking both directions yields completeness for analytic equivalence relations by regarding any such relation as a quasi-order. Only these last completeness identifications use that external theorem.
\end{proof}

\section{A weighted graph test and its cut faces}\label{sec:poly}
Fix the 580 tags in the linear construction. For a sentence $\varphi$ define a polynomial on the possible labeled output edges by
\[
P_{\varphi,n}(z)=\sum_{X\text{ on }[n],\ L(X)\models\varphi}
\prod_{e\in E(L(X))} z_e .
\]
Here $[n]=\{1,\ldots,n\}$, and we sum once per labeled input. We use projections in the tradition of Valiant \cite{valiant}. Distinct inputs give distinct monomials by the disjoint alternatives on root pairs below. Regularity and common order imply that all monomials have the same degree. This is an indexed model polynomial, with no quotient by isomorphism.

A particular five-name sentence $\tau$ will suffice throughout. It says that the interpreted input is triangle-free. Use the three-name triangle test with the fixed root predicates.

\begin{theorem}[From products to universal signed projections]\label{th:11}
Every four-name sentence gives zero or a common monomial times a product of disjoint binomials. The single family $P_{\tau,n}$ admits every weighted Boolean CNF sum by projection, with $n$ linear in the number of variables, clauses and literal occurrences. The identity holds over the integers and hence over every commutative ring. In particular directed Hamiltonian cycle polynomials are polynomial-size projections over every field. A projection substitutes individual variables or constants, with repetitions allowed.
\end{theorem}
\begin{proof}
Each input edge bit determines two cross matchings, one in each orientation between root pairs. The alternatives use disjoint four-edge monomials $a_{ij},b_{ij}$ for absence and presence. No other bit uses their edges. All remaining edges are fixed, with product $K$. Four names have a constant answer by Lemma~\ref{lem:four}, giving zero or
\[
K\prod_{i<j}(a_{ij}+b_{ij}).
\]
For any sentence we may independently replace either monomial by a variable or constant, setting the remaining factors to one. In particular zeros pin input bits. The common monomial can absorb a global sign.

For a graph $J$ with vertex weights write $I_J$ for the sum over independent sets of the product of the selected weights. Given a CNF, take adjacent true and false vertices per variable carrying its two weights. Add a vertex of weight $-1$ adjacent to both. For every clause add a vertex of weight $-1$ adjacent to the satisfying literal vertices. These auxiliary vertices are mutually nonadjacent. Summing over each gives zero if no neighbor was chosen, one otherwise. This leaves exactly the weighted satisfying assignments.

Replace each edge by a path of length four with three fresh internal weights $-1$. Conditional on the endpoint choices $00,01,10,11$, the sums on the interior are
\[
(-1,-1,-1,0).
\]
Indeed with neither endpoint chosen the sum is $1-3+1$, with one chosen it is $1-2$, and with both chosen it is $1-1$. Thus the resulting bipartite graph $H$ gives $(-1)^{|E(J)|} I_J$. Pin the input on all but one vertex to $H$ and leave the edges from the remaining vertex free. A completion is triangle-free exactly when its free neighborhood is independent. Weight the present alternatives by the vertex weights, the absent ones by one and correct the sign in $K$. This proves the identity including characteristic two.

For directed Hamiltonian cycles on $m$ points use bits for all arcs and require indegree and outdegree one, and reachability of all points from the first in at most $m-1$ steps. This has a polynomial Boolean circuit by successive propagation of reachable sets. Introduce one auxiliary variable per gate, imposing its truth table by forbidding each inconsistent local tuple by a clause and forcing the output true. Each valid input extends uniquely. Give present arcs their variables and all other choices weight one. This proves the last assertion.
\end{proof}
Conversely every evaluation of $P_{\tau,n}$ at zero-one values as an integer counts solutions of a width-three CNF on $\binom n2$ bits. A zero common factor gives zero immediately. Forbid every triangle by a negative three-clause and forbid any zero alternative by a unit clause. This direction uses no negative weights.

\begin{theorem}[An exponential polyhedral jump at linear scale]\label{th:12}
The Newton polytope of $P_{\tau,2m+1}$ has a face affinely isomorphic to the cut polytope of $K_{m+1}$. Consequently its extension complexity is $2^{\Omega(m)}$. Every nonzero four-name example has extension complexity $O(n^2)$.
\end{theorem}
\begin{proof}
Exponent vectors are the input adjacency vectors with repeated, complemented and constant coordinates, including every bit itself. This is an affine embedding. In the triangle-free input polytope take an apex and $m$ pairs of vertices $(i,0),(i,1)$. Require each pair edge present. This is a face by the coordinate upper bounds. Each apex-to-pair block now has at most one edge and each pair-to-pair block at most two, necessarily a matching. Require all those upper bounds simultaneously. They are compatible, for example in a complete bipartite graph separating each pair. These nested faces are faces of the original polytope.

Let $x_i$ be the index of the endpoint joined to the apex. Between two pairs the perfect matching cannot join the two selected endpoints since this would close a triangle. This forces the matching to exchange selected and unselected status. Conversely every bit string works, since the resulting graph is bipartite. The edge between the two zero endpoints has value $x_i\oplus x_j$. Together with $x_i$ these are the coordinates of a cut with the apex fixed on one side. Every other coordinate is constant, repeated or complemented. This proves the affine assertion. Use Fiorini, Massar, Pokutta, Tiwary and de Wolf \cite[Theorem~7]{fiorini} for the cut lower bound, since restricting an extension to a face costs only equations. The four-name polytope is an affine image of a cube by \thm{11}.
\end{proof}

\subsection{A stronger bound from the balanced face}
A second face yields a direct lower bound in the monotone model. The relevant separation argument goes back to Schnorr \cite{schnorr}. For the relation between exact and approximate monotone computation see \cite{cl}. We include the limit argument because the gate measure matters.

\begin{theorem}[Addition gates, including limits]\label{th:13}
Let $n\ge 2$ and put
\[
 B(n)=\begin{cases}
 \binom{n}{(n-1)/2},& n\ \text{odd},\\[2pt]
 \tfrac12\binom{n}{n/2},& n\ \text{even}.
 \end{cases}
\]
Every fan-in two monotone arithmetic circuit over the nonnegative reals computing $P_{\tau,n}$ needs at least $B(n)-1$ addition gates. The same bound holds for coefficientwise limits of circuits with bounded total size, in the sense that a sequence uniformly below this addition bound cannot have this limit. The four-name products have total monotone size $O(n^2)$.
\end{theorem}
\begin{proof}
Allow nonnegative weights at either input to each addition gate. This strengthens the model. First we reduce the limit statement to an exact weighted circuit. Take a subsequence of fixed circuit shape with fixed variable labels and fixed zero gates. Nonzero polynomials with nonnegative coefficients have positive value at the all-ones input. Normalize each live nonzero gate by that value. Products then multiply normalized children. Sums become convex combinations, with the zero branch omitted where necessary. Constants become one. By passing to a subsequence all mixing weights converge simultaneously. The original degrees are bounded by the fixed size, so the output converges after normalization to $P_{\tau,n}/P_{\tau,n}(\mathbf 1)$. The limiting weighted circuit computes it exactly. Drop zero-weight branches.

Give one coordinate of every present-edge alternative weight one and all other coordinates weight zero. Retain only monomials of maximum weight. At each multiplication gate this takes the product of leading parts. At a sum keep only children of maximal weight. Positivity makes the operation exact without extra additions.

The face consists of the balanced complete bipartite graphs. Indeed, in a triangle-free graph of maximum degree $d$ the neighborhood of a maximum-degree vertex is independent. The number of edges is at most the sum of the degrees outside this neighborhood, at most $d(n-d)\le\lfloor n^2/4\rfloor$. Balanced complete bipartite graphs attain equality. Equality forces the outside independent with each outside vertex adjacent to all $d$ inside vertices, and the parts balanced.

Keep one distinct variable for each of the two alternatives for every unordered pair and set all other variables to one. The $B(n)$ resulting monomials encode the balanced cuts without choosing an orientation. They are \emph{separated} in the following sense. If a third cut monomial divides the product of two cut monomials, it is one of those two. To see this, represent the cuts by binary strings $x,y,z$ with first coordinate zero. Where $x_i\oplus x_j=y_i\oplus y_j$ the string $z$ must have the same parity on that pair. Hence $z\oplus x$ is constant on each level set of $x\oplus y$ and is zero on the level set containing the first point. Thus $z=x$ or $z=y$.

Here are details of the gate count. A context of a gate is a monomial obtained on a path to the output by taking one sibling monomial at each product and using only positive branches at sums. Every gate monomial times every such context occurs at the output. Each live gate therefore has a fixed degree zero or one in each pair group, since the output has degree one in each group. Its contexts use precisely the complementary groups.

A gate containing two distinct monomials has only one context monomial. Otherwise crossing two gate choices with two context choices gives four distinct output monomials. The product of the first and fourth contains the second, contradicting separation. For the same reason a product has at most one child with more than one monomial, since two varying children give the same rectangle in a fixed context.

Replace each gate of nonsingleton support by the set of output monomials obtained with its unique context. Products merely pass along the set of the varying child. Sums union the two sets, taking a singleton child with its incoming context. Thus the output support is generated by a binary union circuit from singleton leaves, with at most the original number of additions as union gates. A connected circuit with $s$ binary unions has at most $s+1$ leaves by counting edges, including when leaves are duplicated. It follows that $s\ge B(n)-1$. The singleton output case is immediate. The upper bound for four names follows from \thm{11}.
\end{proof}

The lower bound concerns monotone circuits. The signed projection in \thm{11} is a separate result and does not justify a monotone lower bound by itself.

\section{Universal hosts and queries}\label{sec:hosts}
A graph used as an ambient host may carry weights or lists in a problem even when its own language has no labels. We specify that distinction in each result.

\paragraph{Host lemma.} Any finite bipartite graph $R$ without isolated vertices embeds as an induced graph into a vertex-transitive triangle-free graph of diameter two, chromatic number four and the 3-extension property on an elementary abelian group of order $O((1+|R|)^8)$, where $|R|$ counts vertices. Indeed apply the two-space label and matrix formula in \thm{1} directly to $R$, raising the minimum dimensions to three. Use index $\delta(b_i)$ for each vertex. Put the left vertices on one side with bit zero, the right vertices on the other with bit one. Cross adjacency says exactly that the label sum is in $D$, and within a part there are no mates. The support lemma requires only the line bounds. We do not use the decoding of $U,V,W$ here.

\begin{theorem}[Weighted universality of one transitive host]\label{th:14}
For each $s\ge2$ there is a fixed host of the preceding kind $Z_s$ of order $O(s^{16})$ whose multivariate independence polynomial projects to that of \textbf{every} graph on at most $s$ vertices, over every commutative ring. The allowed constants are $0,1,-1$. Consequently the same host handles every weighted CNF whose initial graph in \thm{11} has at most $s$ vertices.
\end{theorem}
\begin{proof}
Replace all edges of the complete graph on $s$ points by internally disjoint paths of length four. Add a disjoint edge. This bipartite graph has order $O(s^2)$. Use the host lemma and set activities off this induced copy to zero. For a desired graph retain its original vertices with their weights and give weight $-1$ to all three interiors on each desired edge. Set all remaining activities to zero, except for the disjoint edge. The path identity in \thm{11} produces a sign per retained edge. If the number is odd give both vertices of the disjoint edge weight $-1$, contributing $1-1-1=-1$. Otherwise give both weight zero. This proves the identities.
\end{proof}

\begin{theorem}[Simultaneous homomorphism profiles on a fixed host]\label{th:15}
For each $n\ge1$ one host $Y_n$ of order $O(n^{16})$ suffices for all simple targets $X$ of order $n$. Every simple pattern $P$ has a bipartite pattern $P^*$ of order $3|V(P)|+|E(P)|$ with four list colors such that
\[
\operatorname{hom}(P,X)=\operatorname{listHom}(P^*,Y_n).
\]
Only \textbf{one} of the four allowed lists depends on $X$, identically for all patterns. The correspondence also preserves and reflects injectivity. Thus for any collection of patterns the ordinary density profile equals the list profile normalized entrywise by $n^{|V(P)|}$. This includes simultaneous logarithmic limits wherever defined.
\end{theorem}
\begin{proof}
Use the host lemma on the bipartite graph having $A_i,B_i$ on one side and $I_i,E_{ij}$ on the other, for $1\le i,j\le n$. Join $I_i$ just to $A_i,B_i$, and $E_{ij}$ just to $A_i,B_j$. The lists are all vertices of each of the four indicated kinds in the copy, restricting the last kind to ordered edges of $X$.

For each pattern vertex create an $A,I,B$ path in that order. Orient each pattern edge arbitrarily and insert an $E$ vertex between the source's $A$ and target's $B$. Its list enforces the required edge, while each $I$ enforces equality. Every homomorphism has one and only one extension. Distinct vertex images force distinct images of the $I$ vertices and distinct ordered pairs for distinct edges by simplicity. This gives the injective assertion as well. Division by the original normalization gives exact equality before passage to limits.
\end{proof}
\textbf{Weighted consequence.} The same construction with weights on individual list entries represents every finite sum of products of unary and binary factors on a common finite domain. Keep all $E_{ij}$ available and give the occurrence for a factor $f$ weight $f(i,j)$ there. Use one occurrence per factor, including repetitions or loops, and place unary weights on the $A$ copies. The unique extension proof works over any commutative semiring. In particular with addition replaced by minimum and multiplication by ordinary addition, the path with factors $a(i,k),b(k,j)$ and fixed endpoint indices returns exactly the $(i,j)$ entry of the distance product. This identity gives no improved running time.

\begin{theorem}[Exact query and span transfer]\label{th:16}
On the indexed family $L(X)$ every Boolean property of $X$ has exactly its original deterministic and bounded-error randomized adjacency query complexity. It has exactly its original multilinear degree over any field, minimizing degree among polynomials correct on the promise, and its original minimum number of rows in a literal span program with free rows allowed. In particular a single five-name graph sentence needs $\binom n2$ deterministic queries on the indexed family of order $580n$ and $\Omega(n^2)$ randomized queries even when labels may be permuted.
\end{theorem}
\begin{proof}
Every output adjacency is a constant, one input coordinate or its complement, and each input coordinate occurs literally as an output adjacency by the root bits. Replace probes in either direction, reversing answers when required. This preserves randomization. The same substitutions preserve polynomial degree after multilinearization. In a span program acceptance means that a target vector belongs to the span of the free rows and the rows whose literal labels hold. Substitute the same literals, dropping false rows and making true ones free. This preserves size in both directions. This argument allows both signs of literals.

Use the sentence asserting completeness of the decoded graph. On a complete input every pair must be tested since any untested pair may be absent. For error at most $1/3$, coupling the random coins on the complete input and each one-edge deletion forces probability at least $1/3$ of probing that bit on the complete input. Sum over bits. Allowing all relabelings includes the original hard instances. The sentence still makes sense on these graphs by the parameter-free decoding. At width four every sentence is constant.
\end{proof}

The query identity allows one to transfer more general input lower bounds, for example those on homomorphism-increasing properties in \cite{evasiveness}. The profile identity uses lists and the original normalization. Ordinary uncolored densities of the host are a different invariant, a distinction relevant to the profiles in \cite{noel}.

\section{Positive projections and succinct choices}\label{sec:choices}
The following two results use projections without negative constants or unweighted decisions. They avoid the cancellations used for the triangle-free input polynomial. The distinction between bounded local data and exponentially long witnesses also appears in the prequadratic satisfiability problem of Cantone \cite{cantone}. We give a direct proof for graphs.

\begin{theorem}[Positive counting by a fixed sentence]\label{th:17}
There is a single five-name sentence $\sigma$ for which $P_{\sigma,n}$ of the indexed model construction projects onto every weighted Boolean CNF sum with just constants zero and one and the desired assignment weights. The number $n$ is $O(1+v+c)$ for $v$ variables and $c$ clauses, regardless of the number of incidences. The projection is bijective on the contributing choices before equal variables are identified. In particular it works over arbitrary commutative semirings.
\end{theorem}
\begin{proof}
Use a core color for each of positive literals, negative literals, clauses and the flag. Give one vertex to each literal, each clause and the unique flag. Join each complementary pair, and join clauses to their literals. Attach the three pendant paths specifying each color as in \thm{5}. The only free edges are between literal vertices and the flag. These choices do not affect any color, since the core has degree at least three and every added neighbor is in the core.

Use a fixed sentence saying that exactly one member of each adjacent positive-negative pair has a flag neighbor, and that each clause has a literal neighbor with a flag neighbor. The unary predicates and edge conditions use at most four names. On these inputs the satisfying choices are exactly one per satisfying assignment, including variables occurring in no clause. An empty clause fails the test. Translate through the linear lift to obtain $\sigma$. Pin all other input bits by zeroing the unwanted alternative. Give each selected literal its weight on the corresponding present alternative, setting all unused factors to one. This proves the assertion. In particular a Boolean circuit with a designated true output gives the sum over its accepted inputs by the unique gate-extension clauses of \thm{11}.
\end{proof}

\begin{theorem}[Succinct choice]\label{th:18}
Use the following precise representation. A description specifies $d$ in unary and a Boolean circuit on two $d$-bit vertex indices with three possible output symbols, absent, present and free. Evaluate only on the increasing orientation of distinct pairs of $[0,2^d)$. Complete the free positions independently. For each completed graph take the small Cayley realization from \thm{1} with deterministic labels described below. The decision problem asks whether \textbf{some} member satisfies a fixed sentence.

For every four-name sentence this problem is constant on valid descriptions. For one fixed five-name sentence it is NEXPTIME-complete under polynomial many-one reductions. Equivalently the choices can be implemented directly by disjoint pairs of switches in the Cayley connection set, each switch exchanging two generators. Every setting gives a triangle-free, four-chromatic, diameter-two graph with the 3-extension property on the same group for that description.
\end{theorem}
\begin{proof}
Use the two binary spaces in \thm{1}. Index the ten roles by distinct four-bit tags including the interior positions, and concatenate a tag and a vertex index after the leading one in the appropriate space. The dimension of each space is $d+5$, still giving order $O((2^d)^8)$. For a possible free edge $xy$ the change in $D$ is precisely the two distinct sums
\[
b_{U_x}+b_{V_y},\qquad b_{U_y}+b_{V_x}.
\]
For each sum $a$ the generator with index difference $\delta(a)$, side difference one and bit difference zero is replaced by the one with bit difference one when the edge is chosen. Both switches use the same choice. Different edge positions have disjoint switches. All other generators are fixed. The two-space labels can be parsed directly from the difference. A singleton is recognized by its one nonzero part and a possible edge sum by its two nonzero parts. For cross-block $U,V$ pairs read the circuit on the sorted indices. All other incidences are determined by the fixed paths. Thus the description also supplies a polynomial-size rule on generator indices returning either a fixed membership bit or a specified choice bit or its complement. The hardness below holds within this format of coupled switches.

By \thm{1} four names are constant. For five use the local translation of the four-name literal and clause test from \thm{17}. Membership in nondeterministic exponential time follows by guessing the at most $2^{2d}$ choices and evaluating the fixed sentence by nested finite quantification on an exponentially bounded graph.

\textbf{Hardness.} Let a fixed nondeterministic machine deciding a language within $2^{p(l)}$ steps on length $l$ be given. Use a one-sided tape and accepting and rejecting absorbing states. Increase the polynomial bound for the usual tape simulation if needed. Choose a power of two $T$ with polynomially many index bits, larger than twice the time bound plus the input length and a constant. Construct a CNF for a $T$ by $T$ tableau as follows.

\begin{itemize}
\item A Boolean variable for each time, position and label says that this label occurs there. A label is a symbol or a symbol with a head state. Constant-length clauses impose at least one and pairwise at most one label per site. Unit clauses fix the initial configuration.
\item Use a constant number of additional bits per time for a transition choice. Number the alternatives in each head state and symbol, sending unused codes to rejection. This makes the update deterministic given the row bits. For each nonfinal time and position, forbid every incompatible tuple of the three current local labels, the row choice and the next central label by a clause negating their conjunction. Treat missing neighbors as fixed boundary symbols. Use the prescribed left-end convention and a rejecting right boundary on exit. The latter is unreachable before absorption. Define the local rule arbitrarily on patterns with several heads.
\item In the final row forbid every nonaccepting head label at every position. The initial row has one head and each actual transition preserves this fact, since all windows use the same row choice. Induction proves that the CNF is satisfiable exactly on acceptance.
\end{itemize}

Variable and clause identifiers consist of a finite kind, time and position fields and a bounded number of local indices. Whether a tuple is used, and whether a given literal belongs to a given clause, follow from equality, successor, boundary and finite table tests on polynomially many bits. For the input row a disjunction over the $l$ input positions suffices. Thus these predicates have polynomial-size circuits constructible in polynomial time by writing the comparisons bit by bit, propagating a carry for successor and using the fixed finite tables.

Use these identifiers with fixed tags for the two literals, clause, flag and the finitely many pendant-path roles. Choose $d$ large enough for all fields. Unused codes are isolated vertices. A pair circuit tests the complementary-pair, clause-incidence and private-path conditions above, making exactly literal-to-flag edges free. It is polynomial in $l$. Padding vertices do not satisfy core tests or change paths. By \thm{17} the local sentence holds for a completion exactly when the original machine accepts. This proves hardness.
\end{proof}
Here unrestricted sentence satisfiability on finite graphs and fixed-sentence choice on a succinct family have different quantifier orders. The latter problem has an explicit finite size bound on each instance.

\subsection{Scope of the reductions}
The signed and positive projections transfer lower bounds for the directed Hamiltonian cycle polynomial to the projecting families at their respective sizes, provided the circuit model allows the substitution constants. In particular the signed projection requires $-1$. For approximation one needs a model closed under the indicated substitutions. The reverse reduction of \thm{11} transfers upper bounds for counting width-three CNF assignments to zero-one evaluation at $N=\binom n2$ variables. Variables omitted from all clauses contribute a factor of two each. These are the two directions relevant to the circuit and counting questions considered in \cite{vp,eth}. No quantitative claim of either manuscript is used here.

\section{Questions}\label{sec:end}
The proof leaves a gap between polynomial size and functoriality. Does every finite graph admit an isomorphism-preserving polynomial-size realization in $\cG$ with the same five-name interpretation? The lower bound for permutation-equivariant linear labels in \thm{3} has a narrower hypothesis. It says nothing about more general presentations of the ambient group.

There is also a distinction between the theory of a particular transitive graph and the isomorphism relation on the models of a fixed theory. Can the reduction of \thm{10} be realized by vertex-transitive models of one decidable pseudofinite theory? The weak monadic upper translation for the free construction quantifies over finite subsets. The elementary map argument for the linear construction uses only ordinary first-order formulas. An answer by combining the two constructions would need to account for this difference.

\paragraph{Acknowledgment.}
The author used AI assistance in developing proofs, reviewing the literature, drafting the manuscript and checking the arguments. The proofs are informal.

\end{document}